\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Affine embeddings of self-similar sets by delayed substitutions},pdfauthor={Mack Grenfell},pdfsubject={Fractal geometry and geometric measure theory},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Affine embeddings of self-similar sets\\by delayed substitutions\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
Let a nonconstant affine image of a self-similar set $X$ lie in a
strongly separated self-similar set $Y$. We prove that some positive
integer power of each defining contraction ratio of $X$ is a product
of defining ratios of $Y$. The dimensions and rotations are arbitrary,
and $X$ need not satisfy a separation condition. This proves the
Feng--Huang--Rao embedding conjecture for strongly separated targets.
The proof arranges changes in disjoint blocks of an address so that
their effects have comparable size at one later scale. We also deduce
a strict Assouad dimension bound for smooth intersections under an
arithmetic obstruction.\par
\endgroup

\section{The arithmetic of an embedding}

Consider finite families of contracting similarities
\[
 f_i(x)=\alpha_i U_i x+t_i \quad(i\in I),\qquad
 g_j(y)=\beta_j V_j y+c_j \quad(j\in J)
\]
on $\R^d$ and $\R^p$, respectively. The ratios lie in $(0,1)$ and
the matrices are orthogonal. Let $X=\bigcup_i f_i X$ and
$Y=\bigcup_j g_j Y$ be their nonempty compact attractors. Write
$f_u=f_{u_1}\circ\cdots\circ f_{u_n}$ and
$\alpha_u=\prod_{k=1}^n\alpha_{u_k}$, and similarly for $g_v$ and
$\beta_v$. The empty word gives the identity and ratio one.

\begin{theorem}\label{main}
Suppose the sets $g_jY$ are pairwise disjoint. If $F$ is affine,
$F(X)\subset Y$ and $F(X)$ contains at least two points, then for each
$i\in I$ there are an integer $m\ge1$ and a nonempty word $v$ over $J$
such that
\begin{equation}\label{arith}
                    \alpha_i^m=\beta_v .
\end{equation}
\end{theorem}

Equivalently, each $\log\alpha_i$ is a linear combination of the
$\log\beta_j$ with nonnegative rational coefficients.
Feng, Huang and Rao \cite[Conjecture~1.2]{FHR} proposed this condition
for affine embeddings of totally disconnected self-similar sets.
We require strong separation of the target. The question for general
totally disconnected targets is still open here. Theorem~\ref{main}
also applies to projections that are nonconstant on $X$.

On the line, Algom, Hochman and Wu \cite[Conjecture~1.1]{AHW} ask for
membership of each source logarithm in the rational span of the target
logarithms for strongly separated systems. They prove this, in
particular, for algebraic contraction ratios and under a more general
Diophantine condition. Theorem~\ref{main} answers their question
without an arithmetic hypothesis. For instance, a strongly separated
target with ratios $1/3$ and $1/5$ cannot contain a nonconstant affine
image of a self-similar set with a defining ratio $3/5$. Rational span
alone gives no obstruction in this example.

\topic{Idea of the proof}
We normalize an embedding along a random source address, in the spirit
of \cite{AHW}. At a given time we can replace the next block of source
letters and change the corresponding target word. We only allow
replacements preserving the target contraction ratio. If the arithmetic
conclusion fails, we find many possible orders of magnitude for the
effect of such a change on the normalized map.

A tiny change made now grows under later normalizations. We assign
each change a later time when it reaches a prescribed size. The main
counting step finds many disjoint blocks with the same assigned time.
There is no need to estimate the longest delay as a function of block
length. This use of contributions from widely separated earlier stages
was suggested by the multiscale argument of Kittle and Kogler
\cite{KK}. Here strong separation lets us carry out \emph{every subset}
of the chosen changes. The resulting points in $Y$ form a chain that
crosses a long distance in uniformly small steps, which strong
separation forbids.

\section{A binary source and normalized maps}\label{binary}

We first treat the case of two source similarities $f_0,f_1$ of the
same ratio $\alpha$ with a nonsingleton attractor. We prove
\begin{equation}\label{binary-conclusion}
               \alpha^m=\beta_v\quad\text{for some }m\ge1
                        \text{ and }v\ne\varnothing .
\end{equation}
We work in the affine hull of $X$, identified isometrically with
$\R^d$. Each source similarity maps this hull onto itself, by
inclusion and equality of dimensions. Write $F(x)=Ax+b$, so
$\norm{A}>0$ in operator norm. Assume for a contradiction that
\eqref{binary-conclusion} fails.

Let $\Delta$ be the minimum distance between distinct first-level
pieces of $Y$. There are at least two pieces since $F(X)$ is
nonsingleton, and $\Delta>0$. Put
$\rho=\min_j\beta_j$ and $\tau=\max_j\beta_j<1$.
For $0<r<1$ stop each address at its first prefix $v$ with
$\beta_v\le r$. Then $\rho r<\beta_v\le r$. Two distinct stopped
pieces have distance greater than $\Delta r$, since their common prefix
has ratio greater than $r$. Also, for \emph{any} word $w$, a point
of $g_wY$ and a point of $Y\setminus g_wY$ have distance at least
$\Delta\beta_w$.

Fix $C>0$ with $C\Delta>\norm{A}\diam X$ and an integer $i_0$ with
$C\alpha^{i_0}<1$. For a binary address $\xi$ let $\xi|i$ denote its
first $i$ symbols. For each $i\ge i_0$, the set $Ff_{\xi|i}X$ lies
in a unique piece $g_{v_i}Y$ stopped at $C\alpha^i$, by the diameter
bound above. The words $v_i$ are nested, with repetitions allowed.
In particular $v_i$ depends only on $\xi|i$. Put
\[
 F_i=g_{v_i}^{-1}Ff_{\xi|i},\qquad
 a_i=\norm{DF_i}=\norm{A}\alpha^i/\beta_{v_i}.
\]
Here and below juxtaposition of maps means composition.
The numbers $a_i$ lie between $\norm{A}/C$ and
$\norm{A}/(\rho C)$. For $i_0\le k\le t$, denote by
$\beta_{k,t}$ and $V_{k,t}$ the ratio and orthogonal part of
the target suffix from $v_k$ to $v_t$. We have
\begin{equation}\label{ratio}
      \rho\alpha^{t-k}\le\beta_{k,t}\le\rho^{-1}\alpha^{t-k}.
\end{equation}
In particular all possible suffixes for $t-k=n$ have length at most
$C_0(n+1)$ for a fixed $C_0$, since a word of length $l$ has ratio
at most $\tau^l$.

\begin{lemma}\label{rare}
For any finite set $S\subset\R$ there is an open neighbourhood $U$
of $S$ such that, along every address, at most $N/4+O_S(1)$ of the
times $i_0\le i<i_0+N$ have $a_i\in U$.
\end{lemma}
\begin{proof}
Choose $L>4|S|$. For $1\le t-i\le L$, the quotients
$a_t/a_i=\alpha^{t-i}/\beta_{i,t}$ lie in a fixed finite set
avoiding one, by our contradiction hypothesis. This also holds for
an empty suffix, since $\alpha<1$. The lower bound on $a_i$ now
gives a uniform positive lower bound on $|a_t-a_i|$ for these gaps.
Take intervals about the points of $S$ of smaller diameter. Each
interval receives at most one visit in any $L$ consecutive times.
\end{proof}

Equip the vector space of affine maps $D\colon\R^d\to\R^p$ with
$\norm{D}_X=\max_{x\in X}|D(x)|$. This is a norm because $X$ spans
affinely. All $F_i$ lie in the compact set of affine maps taking $X$
into $Y$. By equivalence of norms there is a constant $C_1$ such that
$\Lip(D)\le C_1\norm D_X$. For the probability $\mu$ on $X$ given by
independent fair binary symbols there is a $p_0>0$ such that
\begin{equation}\label{noncon}
    \mu\{x:|D(x)|\ge\tfrac12\norm D_X\}\ge p_0
                    \qquad\text{for every affine }D.
\end{equation}
Indeed the inequality inside the braces holds on a ball of fixed
radius about any maximizer in $X$, intersected with $X$. Such balls
have uniformly positive mass by full support and compactness.

\section{How many sizes of change are possible?}

\subsection{Coincidences of normalized maps}

Fix $x_0\in X$. We use a bound on the number of points $f_u x_0$
that can lie on a quadric, counting addresses with multiplicities.

\begin{lemma}\label{quadric}
There is a $\kappa\in(0,1)$ such that, for every sufficiently large
$n$ and every nonzero real polynomial $P$ on $\R^d$ of degree at most
two,
\[
       \#\{u\in\{0,1\}^n:P(f_u x_0)=0\}\le 2^{(1-\kappa)n}.
\]
\end{lemma}
\begin{proof}
First suppose $P$ vanishes on $X$. Fix $x\in X$ and take arbitrarily
long words $u$ with $x\in f_u X$. The sets
$\alpha^{-|u|}(f_u X-x)$ are isometric copies of $X$ containing the
origin. A subsequence converges to an isometric copy of $X$, by
compactness of the rotations and boundedness of the translations.
Taylor expansion at $x$ shows that the linear functional $DP(x)$
vanishes on this limiting copy. Indeed the remainder after division
by $\alpha^{|u|}$ tends to zero uniformly. Thus $DP(x)=0$ by full
affine span. Each partial derivative of $P$ is affine and vanishes
on $X$, hence is identically zero. It follows that $P=0$.

Consequently, for each polynomial with coefficient vector of norm
one, some cylinder of $X$ misses its zero set. This holds on a
neighbourhood of the coefficient vector by compactness of the
cylinder. A finite subcover and refinement to a common level give
an integer $q\ge1$ at which at least one cylinder is missed by the
zero set of each nonzero polynomial. Apply this to $P\circ f_w$ at
every prefix $w$, using invertibility of $f_w$. At most
$2^n(1-2^{-q})^{\lfloor n/q\rfloor}$ words survive. This suffices.
\end{proof}

Fix a prefix $\xi|i$ and a block length $n$. For $u\in\{0,1\}^n$
let $w(u)$ be the target suffix obtained by extending this prefix
by $u$. Thus the normalized map after the extension is
\[
                    H_u=g_{w(u)}^{-1}F_i f_u .
\]
\begin{lemma}\label{multiplicity}
For every sufficiently large $n$ there are a finite set $S_n$, a
neighbourhood $U_n$ as in Lemma~\ref{rare}, and a $\delta_n>0$ with
the following property. If $a_i\notin U_n$ and $\mathcal C$ is a
set of extensions with the same target ratio $\beta_{w(u)}$, then
\[
   \diam\{H_u:u\in\mathcal C\}\le\delta_n
       \quad\Longrightarrow\quad
   |\mathcal C|\le 2^{(1-\kappa)n}.
\]
Here the diameter uses $\norm{\cdot}_X$ and $\kappa$ is as in
Lemma~\ref{quadric}.
\end{lemma}
\begin{proof}
Consider any list of more than $2^{(1-\kappa)n}$ distinct extensions
$u$, each paired with one of the possible target words $w(u)$,
all of ratio $\beta$. If affine maps $G,H$ satisfy
$G f_u=g_{w(u)}H$ for this whole list, the linear part of $G$ is
uniquely determined. In fact for a second solution $G',H'$ to the
same list we have
\[
       |(G-G')(f_u x_0)|^2=\beta^2|(H-H')(x_0)|^2 .
\]
The right side is constant. By Lemma~\ref{quadric} the squared norm
of $G-G'$ is constant on all of $\R^d$. The linear part of $G-G'$
must vanish.

There are only finitely many such lists, by the length bound on
$w(u)$. Collect the resulting norms of linear parts in $S_n$ and
take $U_n$ from Lemma~\ref{rare}. If no $\delta_n>0$ worked, we
could fix a list and take a converging sequence of parents $F_i$
outside the exclusion, with the diameters of the corresponding
child maps tending to zero. The limit parent would yield a common
child, but its linear part would have norm outside $U_n$.
\end{proof}

\subsection{Distance bins}

Fix $\eta>0$. Partition the orthogonal group of $\R^p$ into finitely
many sets of operator-norm diameter at most $\eta$. Group the
extensions $u$ by the value of $\beta_{w(u)}$ and the part of the
partition containing $V_{w(u)}$. There are at most
\begin{equation}\label{classcount}
                  C_\eta(C_0(n+1)+1)^{|J|}
\end{equation}
classes, since the ratio depends only on the letter counts in
$w(u)$. We require exact agreement of ratios and only approximate
agreement of rotations.

Take $\xi$ with independent fair symbols. Write $x_e\in X$ for the
point coded by the tail of $\xi$ after position $e$. Given the
actual extension $u$ from $i$ to $e=i+n$, call an integer $l$
\emph{available} if there is an extension $u'$ in the same class
such that $d_e=H_{u'}-H_u$ satisfies
\begin{equation}\label{avail}
       \alpha^{l+1}<\norm{d_e}_X\le\alpha^l,\qquad
        |d_e(x_e)|\ge\tfrac12\norm{d_e}_X .
\end{equation}
The map $d_e$ may depend on the bin $l$.

\begin{lemma}\label{bins}
There is a constant $c>0$ with the following property. Given $\eta>0$
and any integer cutoff $L$, for every sufficiently large $n$ there
exists a finite $D_n\ge L$ such that, conditionally on any prefix
$\xi|i$ with $a_i\notin U_n$, the expected number of available $l$
in $[L,D_n]$ is at least $cn$.
\end{lemma}
\begin{proof}
In each class form a tree by splitting the child maps into clusters.
Split a cluster of diameter $r>\delta_n$ into at most $B$ sets
of diameter at most $r/2$, assigning each word to just one of them.
A constant $B\ge2$ works by covering a unit ball of the finite-dimensional
normed space by balls of radius $1/4$ and rescaling. Stop at diameter
at most $\delta_n$. By Lemma~\ref{multiplicity} each leaf has at most
$2^{(1-\kappa)n}$ words.

Choose $\theta>0$ with $\theta\log_2 B<\kappa/2$. The number of words
at leaf depth less than $\theta n$ is at most the product of
\eqref{classcount}, $B^{\lceil\theta n\rceil}$ and $2^{(1-\kappa)n}$.
For large $n$ this is less than $2^{n-1}$. Thus a uniform word has
expected depth at least $\theta n/2$.

At each internal ancestor of diameter $r$, one of the two points
realizing its diameter lies at distance in $[r/2,r]$ from $H_u$.
Charge that ancestor to the bin of the distance, as in the first
part of \eqref{avail}. Each bin receives at most
$2+\lceil\log_2(1/\alpha)\rceil$ charges, since diameters decrease
at least geometrically by a factor of two. The distances used
are greater than $\delta_n/2$ and at most $\diam Y$. Thus all the
charged indices lie between a fixed lower bound and some finite
$D_n$, with no dependence on the prefix. Discarding bins below
$L$ removes only a bounded number for fixed $L$.

For each remaining charged bin choose one witness using only the
prefix and the block. Given these symbols, the independent tail has
law $\mu$. By \eqref{noncon} the witness passes the second test in
\eqref{avail} with probability at least $p_0$. Summing these
probabilities gives the assertion. No independence between tests is
required.
\end{proof}

\section{Synchronizing the substitutions}

We want changes in many separated blocks to have comparable sizes
at a single observation time $T$. A change made at the end $e$ of a
block is magnified by $\beta_{e,T}^{-1}$, of order $\alpha^{e-T}$.
Thus a bin $l$ at $e$ should be observed at $T=e+l-h$ to see an
effect of order $\alpha^h$.

\begin{lemma}\label{packing}
Fix $\eta>0$ and positive integers $M,h,g$. There are an address
$\xi$, a time $T$ and $M$ blocks $(i,e]$ with $i\ge i_0$, separated
by gaps of at least $g$ symbols and ending by $T-g$, with the
following property. For each block the bin $l=T-e+h$ is available.
In particular its chosen change satisfies
\begin{equation}\label{window}
       \rho\alpha^{h+1}<\frac{\norm{d_e}_X}{\beta_{e,T}}
                          \le\rho^{-1}\alpha^h .
\end{equation}
\end{lemma}
\begin{proof}
Choose $K$ so large that $cK/8>M$, with $c$ as in Lemma~\ref{bins}.
Use that lemma to choose $K$ block lengths $n_j\ge g$ successively.
Start with cutoff $L_1=h+g$. Once $n_j$ and its finite upper bound
$D_{n_j}$ are fixed, choose
\[
                    L_{j+1}>D_{n_j}+n_j+g .
\]
Then choose $n_{j+1}$ sufficiently large for that cutoff. The
construction permits arbitrarily large values of $D_{n_j}$.

Consider all starts $i_0\le i<i_0+N$. For length $n_j$ skip a
start if $a_i\in U_{n_j}$. For each remaining start and each
available $l\in[L_j,D_{n_j}]$ assign weight $1/n_j$ to
\begin{equation}\label{time}
                         T=i+n_j+l-h .
\end{equation}
The exclusion depends only on the prefix. By
Lemmas~\ref{rare} and~\ref{bins}, the expected total weight is at
least $cKN/2$ for all sufficiently large $N$. Indeed for each $j$
at least $3N/4-O_{n_j}(1)$ starts survive along every path, and the
conditional expected contribution at a surviving start is at least
$c$. All observation times lie in an interval of $N+O(1)$ integers
because all the lengths and upper delay bounds were fixed before $N$.
Some address and one time $T$ therefore receive weight at least
$cK/4$.

At this $T$ the blocks of length $n_j$ lie in the range
\[
               (T+h-D_{n_j}-n_j,\ T+h-L_j] .
\]
The ranges are separated by at least $g$ symbols and end by $T-g$.
Within a range, each start has at most one contributing $l$ by
\eqref{time}. Choose the leftmost remaining block and discard it and
all following blocks that fail the gap condition with it. Each
selection removes at most $n_j+g\le2n_j$ starts including itself,
hence at most two units of weight. This yields at least $M$ blocks.
Finally \eqref{window} follows from \eqref{avail}, \eqref{ratio}
and \eqref{time}.
\end{proof}

\section{A chain in the target}

Fix an arbitrarily large integer $M$. Set $\lambda=\rho\alpha/2$.
Choose $h,g\ge1$ sufficiently large and $\eta>0$ sufficiently small
that
\begin{equation}\label{small}
 M\rho^{-1}\alpha^h<\Delta,\qquad
 M\rho^{-1}\big(M\eta+C_1\diam X\,\alpha^g\big)<\lambda/10 .
\end{equation}
Apply Lemma~\ref{packing}. Fix the address, the observation time $T$,
the $M$ blocks and one witness for each. We will use all subsets of
the substitutions so obtained. There is no resampling of the address
in the rest of the proof.

\subsection{Keeping every substitution inside the target}

Divide the interval $(i_0,T]$ into the selected blocks and their
intervening, initial and final gaps, omitting empty gaps. At each
segment $(k,k']$ the reference source and target words are the
original block of letters and the suffix from $v_k$ to $v_{k'}$.
For a selected block we can instead use its witness word and
the corresponding target suffix, both chosen at the reference
prefix. In either case the chosen pair $u,w$ satisfies
\begin{equation}\label{ref}
    F_k f_u X\subset g_wY,\qquad
    \beta_w=\beta_{k,k'},\qquad
    \norm{V_w-V_{k,k'}}\le\eta .
\end{equation}
For a gap these are the reference words and there is no rotation error.

Let $S$ be any subset of the selected end times and make exactly
those substitutions. For segment boundaries $e\le k$, write
$\widehat f_{e,k}$ for the composition of the chosen source maps
between them and $\widehat V_{e,k}$ for the ordered product of the
chosen target orthogonal parts. Both are the identity when $e=k$.
Starting at $F_{i_0}$, apply the operation $G\mapsto g_w^{-1}G f_u$
for each segment in order. The result at boundary $k$ is $F_k+Z_k$
where
\begin{equation}\label{errors}
      Z_k=\sum_{\substack{e\in S\\ e\le k}}
            \beta_{e,k}^{-1}\widehat V_{e,k}^{-1}
                  \big(d_e\circ\widehat f_{e,k}\big).
\end{equation}
Indeed the operation on $F_k$ alone gives $F_{k'}$, with $d_{k'}$
added precisely when $k'\in S$. The incoming error contributes
$\beta_w^{-1} V_w^{-1}(Z_k\circ f_u)$. This proves \eqref{errors}
by induction, without commuting any matrices.

We next prove that $(F_k+Z_k)X\subset Y$ at every boundary. This
holds initially. Since $\widehat f_{e,k}X\subset X$ and the target
ratios did not change, \eqref{errors} gives
\begin{equation}\label{errorbound}
 \norm{Z_k}_X\le\beta_{k,T}
       \sum_{\substack{e\in S\\e\le k}}\frac{\norm{d_e}_X}{\beta_{e,T}}
       \le \beta_{k,T} M\rho^{-1}\alpha^h
       <\Delta\beta_{k,T}.
\end{equation}
For the next chosen words $u,w$ the induction hypothesis puts
$(F_k+Z_k)f_u X$ in $Y$. By \eqref{ref} its points are within
strictly less than $\Delta\beta_{k,T}\le\Delta\beta_w$ of $g_wY$.
Every such point of $Y$ belongs to $g_wY$ by separation. This also
holds for empty $w$. Applying $g_w^{-1}$ proves the induction step.

\subsection{Controlling rotations and the evaluation point}

For every selected end $e$ define a vector using the reference path,
\[
      z_e=\beta_{e,T}^{-1} V_{e,T}^{-1} d_e(x_e).
\]
Then $\lambda\alpha^h\le |z_e|\le\rho^{-1}\alpha^h$ by
\eqref{avail} and \eqref{window}. We claim that for every subset $S$
as above,
\begin{equation}\label{partial}
     \dist\left(F_T(x_0)+\sum_{e\in S}z_e,Y\right)
                <\lambda\alpha^h/10 .
\end{equation}
In fact the first $g$ source symbols after $e$ are unchanged.
Hence $\widehat f_{e,T}x_0$ and $x_e$ lie in the same source
cylinder of diameter $\alpha^g\diam X$. The target rotations obey
$\norm{\widehat V_{e,T}^{-1}-V_{e,T}^{-1}}\le M\eta$, by
telescoping the products one whole segment at a time and using
\eqref{ref}. Thus the term of \eqref{errors} for $e\in S$, evaluated
at $k=T$ and $x_0$, differs from $z_e$ by at most
\[
 \frac{\norm{d_e}_X}{\beta_{e,T}}
                \big(M\eta+C_1\diam X\,\alpha^g\big).
\]
Sum over $S$ and apply \eqref{window} and \eqref{small}. Since
$(F_T+Z_T)(x_0)\in Y$, this gives \eqref{partial}.

\topic{Contradiction}
For one signed coordinate direction, at least $M/(2p)$ vectors
$z_e$ have component at least $\lambda\alpha^h/\sqrt p$ in that
direction. Use successive partial sums of these vectors, starting
with zero. Equation~\eqref{partial} gives a chain in $Y$ with
consecutive distances at most $(\rho^{-1}+\lambda/5)\alpha^h$ and
endpoint distance at least
\[
           \left(\frac{\lambda M}{2p\sqrt p}-\frac{\lambda}{5}\right)
                 \alpha^h .
\]
For any nonconstant finite chain in $Y$, let $w$ be the longest
common prefix of the addresses of all points in the chain. Its
diameter is at most $\beta_w\diam Y$, and some consecutive pair
belongs to different children of $g_wY$, with distance at least
$\beta_w\Delta$. Thus the ratio of endpoint distance to largest
step is at most $\diam Y/\Delta$. Taking $M$ sufficiently large
gives the contradiction and proves \eqref{binary-conclusion}.

\section{Arbitrary source ratios}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix a source generator $f_i$ and let $x_i$ be its fixed point.
This point belongs to $X$. The orbit of $x_i$ under all source
words is dense in $X$, since it meets every cylinder. Choose a word
$u$ with $F(f_u x_i)\ne F(x_i)$. For every sufficiently large $n$,
consider the subsystem generated by
\[
                  f_i^n f_u,\qquad f_u f_i^n .
\]
Its attractor lies in $X$. The images of $X$ under the two maps
shrink to $x_i$ and $f_u(x_i)$, respectively. Thus $F$ is nonconstant
on the subsystem attractor for all large $n$. Both maps have ratio
$\alpha_i^n\alpha_u$, so the binary case applies.

Put $b_j=\log\beta_j$. For all large $n$ the number
$n\log\alpha_i+\log\alpha_u$ is a nonnegative rational combination
of the $b_j$. Subtract two consecutive relations. Both
$\log\alpha_i$ and then $\log\alpha_u$ belong to the rational span
of the $b_j$.

Take coordinates in a basis of this span over $\Q$, writing
$A_i,A_u,B_j\in\Q^r$ for these logarithms. Then
$A_i+n^{-1}A_u$ lies in the nonnegative cone generated by the $B_j$.
In each representation we can eliminate dependencies by moving the
coefficients along a linear relation until one positive coefficient
becomes zero and all remain nonnegative. Pass to a subsequence using
the same linearly independent subfamily. The coordinates in that
subfamily are continuous on its span, so $A_i$ has nonnegative
coordinates there as well. These coordinates are rational by
solving the linear system over $\Q$. Clearing denominators gives
\eqref{arith}, with a nonempty word because $\alpha_i<1$.
\end{proof}

\section{Smooth intersections}

The following application uses a rescaling argument related to the
smooth-to-affine principle of Feng, Huang and Rao
\cite[Theorem~1.1]{FHR}. We take derivatives along the affine hull
of $X$. No lower bound on the least singular value is needed.

Recall that $\dim_{\rm A}E$ is the infimum of $s\ge0$ for which,
uniformly over balls of radius $R$ and $0<r<R\le 1$, the part of
$E$ in the ball can be covered by $O((R/r)^s)$ balls of radius $r$.
The source satisfies the open set condition if some bounded nonempty
open set $O$ has $f_i O$ pairwise disjoint and contained in $O$.

\begin{corollary}\label{smooth}
Let $X$ be nonsingleton and $Y$ strongly separated. Suppose that
for some $i\in I$ there is no equality $\alpha_i^m=\beta_v$ with
$m\ge1$ and $v$ nonempty. For $F$ of class $C^1$ on a neighbourhood
of $X$ in its affine hull and $a>0$, put
\[
            E_a=\{x\in X:F(x)\in Y,\ \norm{DF(x)}\ge a\}.
\]
Then $E_a$ has measure zero for every self-similar probability on
$X$ with positive weights on all generators. If the source satisfies
the open set condition, then
\[
                      \dim_{\rm A} E_a < \dim_{\rm H} X .
\]
\end{corollary}
\begin{proof}
There are integers $n_0,k\ge1$ such that for every source word
$u$ of length at least $n_0$ some word $w$ of length $k$ satisfies
$f_{uw}X\cap E_a=\varnothing$. Otherwise there are words $u_n$
of lengths at least $n$ for which every depth-$n$ descendant
meets $E_a$. Choose a point of $E_a$ in each such descendant and
pull them back by $f_{u_n}^{-1}$ to a set $D_n\subset X$. Then
$\sup_{x\in X}\dist(x,D_n)\to0$.

Put $r_n=\alpha_{u_n}$. The images $Ff_{u_n}D_n$ have diameter at
most $C' r_n$ for a fixed $C'$, by a uniform derivative bound near
$X$. If $Y$ is nonsingleton, stop its cylinders at $C''r_n$ with
$C''\Delta>C'$ as in Section~\ref{binary}. The images lie in one
cylinder $g_{v_n}Y$ with $\beta_{v_n}$ comparable to $r_n$. For a
singleton $Y$ take instead a homothety about that point of ratio
$r_n$ in place of $g_{v_n}$.

Choose $z_n\in D_n$. The first-order affine approximations at $z_n$
of $g_{v_n}^{-1} F f_{u_n}$ differ from these maps by $o(1)$
uniformly on $X$. Indeed the Taylor remainder before normalization
is bounded by $r_n\diam X$ times the modulus of continuity of the
derivative at $r_n\diam X$. The linear parts have norms bounded
above and bounded away from zero, by the ratio comparison and
$f_{u_n}z_n\in E_a$. Their values at $z_n$ belong to $Y$, so the
translations are bounded. A subsequence converges uniformly on
$X$ to a nonconstant affine map. This map takes $X$ into $Y$ by
the density of the $D_n$ and compactness of $Y$, contradicting
Theorem~\ref{main}. This proves the missing descendant assertion.

Under a Bernoulli law with least letter weight $p_*>0$, the
conditional probability of surviving each further $k$ symbols is
at most $1-p_*^k$ once the prefix has length $n_0$. This proves
the measure claim, including for sources with overlaps.

Under the open set condition write $s=\dim_{\rm H}X$, so
$\sum_i\alpha_i^s=1$ by the self-similar dimension formula
\cite{Hutchinson}. Choose $0<s'<s$ so close to $s$ that
$\sum_{w\in W}\alpha_w^{s'}\le1$ for every proper subset $W$
of the words of length $k$. Below any cylinder of level at least
$n_0$ and ratio $R'$ meeting $E_a$, retain only descendants
meeting $E_a$, in steps of $k$ symbols. For $0<r<R'$ stop at
ratio at most $r$. The sum of the $s'$-powers of the stopped
ratios is at most $(R')^{s'}$. Each stopped ratio exceeds
$(\min_i\alpha_i)^k r$, giving $O((R'/r)^{s'})$ stopped cylinders.

For small $R$, a ball of radius $R$ meets only boundedly many
cylinders stopped at ratio $R$. Indeed the images of a fixed ball
in $O$ under these incomparable words are disjoint balls of radii
comparable to $R$ in a bounded enlargement of the original ball.
The packing can be made in the original ambient space. Each
stopped parent has ratio $R'\le R$ and level at least $n_0$ when
$R$ is small. Apply the preceding bound when $r<R'$ and use
a bounded cover otherwise. Each cylinder of ratio at most $r$
requires only boundedly many balls of radius $r$. Larger $R$
are covered by increasing the constant, using a fixed finite cover
of $X$ at a small scale. This proves $\dim_{\rm A}E_a\le s'$.
\end{proof}

In particular, let $X,Y$ be strongly separated nonsingleton sets
of the same ambient dimension and let $F$ be a $C^1$ diffeomorphism
between neighbourhoods of $X$ and $F(X)$. If no nonempty source and
target words have the same ratio, then
\[
        \dim_{\rm A}(F(X)\cap Y)
             <\min\{\dim_{\rm H}X,\dim_{\rm H}Y\}.
\]
Apply Corollary~\ref{smooth} in both directions, using compactness
and bi-Lipschitz invariance. For the inverse it suffices to work
near the compact intersection, since the proof only uses
neighbourhoods of points of $E_a$.

\noindent{\footnotesize Preprint generated by OpenAI Codex under
Mack Grenfell's direction. The arguments have had AI checks.
No human verification or peer review is claimed.}
\end{document}